\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,booktabs,enumitem}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{25,58,104}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue]{hyperref}
\hypersetup{pdftitle={Diophantine growth and empirical distributions of pure-strategy loss in finite poker},pdfauthor={Christopher D. Long}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}

\DeclareMathOperator{\dist}{dist}

\allowdisplaybreaks[1]
\setlist[enumerate]{leftmargin=*,itemsep=4pt}
\title{Diophantine growth and empirical distributions\\of pure-strategy loss in finite poker}
\author{Christopher D. Long}
\date{5 December 2026}

\begin{document}
\maketitle
\begin{abstract}
For the finite von Neumann poker game with a fixed real bet \(b>0\), let
\(W_1(n)\) be the first player's loss from being restricted to a pure
strategy, summed over the ordered deals of an \(n\)-card deck.
Starting from the exact finite-game formulas of Kulhia and Kuikanm\"aki,
we prove that the ordinary empirical laws of \(W_1(n)/n^{2/3}\) converge
to a probability measure if and only if \(b\) is rational.
For irrational bets of bounded continued-fraction type, the laws remain
in a common compact interval but have distinct subsequential limits,
described by a compact family of affine-lattice distributions.
For unbounded type, entire prefix laws escape to infinity along specified
convergent scales, with a quantitative bound.
We also prove \(W_1(n)=o(n)\) for every irrational bet and determine its
exact upper growth exponent:
\[
\limsup_{n\to\infty}\frac{\log(1+W_1(n))}{\log n}
=\frac{2(\mu(b)-1)}{2\mu(b)-1},
\]
with value \(1\) for \(\mu(b)=\infty\).
An exact criterion characterizes every uniform sublinear power bound.
The proofs are analytic and use no numerical optimization hypothesis.
\end{abstract}

\section{Model and main results}

There are \(n\ge2\) distinct cards, ordered from lowest to highest, and
two cards are dealt uniformly without replacement. Each player antes one.
The first player either checks, leading to a showdown, or bets a fixed
amount \(b>0\). The second player then folds or calls. The first player's
net payoff is \(1\) after a fold and \(\pm(1+b)\) after a called bet;
a checked showdown gives \(\pm1\).

The one-bet game originates in the analysis of poker by von Neumann
and Morgenstern \cite[Section~19]{vNM}. Krityakierne, Thanatipanonda
and Zeilberger asked which finite decks admit pure equilibria
\cite{KTZ}. Kulhia and Kuikanm\"aki derived the separate costs of
pure play \cite{KK}. Their Theorem~16 proves that the first player's
total loss stays bounded exactly for rational bets. For badly
approximable irrational bets they identified the \(n^{2/3}\) scale.
Their Section~23.1 asks for the distribution on that scale and for the
growth at unbounded type.

Let \(V(n)\) be the value with both players unrestricted and \(V_1(n)\)
the first player's best guaranteed value when his strategy must be pure.
Only the first player is restricted in the definition of \(V_1\).
Following \cite{KK}, define
\begin{equation}\label{eq:definitions}
 W(n)=W_1(n)=n(n-1)(V(n)-V_1(n)),\qquad
 Y_n=\frac{W(n)}{n^{2/3}},\qquad
 P_N=\frac1{N-1}\sum_{n=2}^{N}\delta_{Y_n}.
\end{equation}
Here \(\delta_x\) is the unit point mass at \(x\).
Throughout, put
\begin{equation}\label{eq:parameters}
 \alpha=\frac b{b+2},\qquad
 D=(b+1)(b+4),\qquad
 \kappa=\frac D{b+2}.
\end{equation}
For a real \(x\), \(\|x\|=\dist(x,\Z)\), and
\(x_+=\max(x,0)\), \(x_-=\max(-x,0)\).
Constants in \(O_b\) or \(\ll_b\) may depend on the fixed bet \(b\),
but never on the deck size or the convergent index.

For an irrational real number \(x\), its irrationality exponent is
\[
 \mu(x)=\sup\left\{\eta:
   \left|x-\frac pq\right|<q^{-\eta}
   \text{ for infinitely many reduced fractions }p/q,\ q>0
 \right\}.
\]
When \(b\) is irrational, let \(p_k/q_k\) denote the convergents of
\(\alpha\), with positive denominators.

\begin{theorem}[Exact growth and uniform power bounds]\label{thm:growth}
Let \(b>0\) be irrational.
\begin{enumerate}[label=(\alph*)]
\item One has \(W(n)=o_b(n)\), and
\begin{equation}\label{eq:main_exponent}
 \begin{aligned}
 \limsup_{n\to\infty}\frac{\log(1+W(n))}{\log n}
 &=\frac{2(\mu(b)-1)}{2\mu(b)-1},\\
 \liminf_{n\to\infty}\frac{\log(1+W(n))}{\log n}&=0.
 \end{aligned}
\end{equation}
The fraction on the right is interpreted as \(1\) when \(\mu(b)=\infty\).
\item For every \(2/3\le\gamma<1\), with
\(a=\gamma/[2(1-\gamma)]\), the following are equivalent:
\begin{equation}\label{eq:main_power}
 \begin{aligned}
 W(n)=O(n^\gamma)
 &\quad\Longleftrightarrow\quad q_{k+1}=O(q_k^a)\\
 &\quad\Longleftrightarrow\quad
 \inf_{q\ge1}q^a\|q\alpha\|>0.
 \end{aligned}
\end{equation}
\item No bound \(W(n)=O(n^\gamma)\) holds for an irrational bet when
\(\gamma<2/3\). In particular,
\begin{equation}\label{eq:badly_approximable_criterion}
 W(n)=O_b(n^{2/3})
 \quad\Longleftrightarrow\quad
 \alpha\text{ has bounded continued-fraction partial quotients}.
\end{equation}
\end{enumerate}
\end{theorem}

The equivalence \(\mu(\alpha)=\mu(b)\) is proved below, so the exponent
can be expressed directly in terms of the bet. A logarithmic limsup
exponent is different from a pointwise asymptotic: bounded-loss
subsequences coexist with the large excursions used in the proof.

\begin{theorem}[Ordinary distributional dichotomy]\label{thm:distribution}
Fix \(b>0\). The probability measures \(P_N\) in
\eqref{eq:definitions}, on \([0,\infty)\), converge weakly if and only
if \(b\in\Q\). For rational \(b\), the limit is \(\delta_0\).

For irrational \(b\), the failure of convergence has the following
more precise form.
\begin{enumerate}[label=(\alph*)]
\item If \(\alpha\) has bounded partial quotients, the supports of
all \(P_N\) lie in a common compact interval. The cluster set of these
measures contains at least two
distinct probability measures. The complete cluster set is given in
Theorem~\ref{thm:cluster}.
\item For every fixed \(M\ge0\), there is a constant \(C_{b,M}\) such that,
for all sufficiently large \(k\),
\begin{equation}\label{eq:main_escape}
 P_{q_kq_{k+1}^{\,2}}([0,M])
 \le C_{b,M}
 \left[
   \left(\frac{q_k}{q_{k+1}}\right)^{1/3}
   +\frac1{q_{k+1}}
 \right].
\end{equation}
Consequently, if the partial quotients are unbounded, then along every
subsequence with \(q_{k+1}/q_k\to\infty\), the prefix laws at
\(N_k=q_kq_{k+1}^2\) escape to infinity: \(P_{N_k}([0,M])\to0\)
for every fixed \(M<\infty\).
\end{enumerate}
\end{theorem}

These results answer the ordinary-counting distribution and
unbounded-partial-quotient growth questions in \cite[Section 23.1]{KK}.
The distribution theorem concerns weak convergence to a probability
measure on the finite half-line. It does not assert pointwise
divergence of \(Y_n\), nor a logarithmically weighted limit for every
irrational bet.

\section{Exact finite-game input}
\label{sec:finite}

Throughout, $\|x\|=\operatorname{dist}(x,\mathbb Z)$ and
$x_+=\max\{x,0\}$. For a deck size $n\ge2$, put
\[
 c=n-\frac12,\qquad t_0=\frac c\kappa.
\]
For an integer pair $(p,t)$, write
\[
 \delta=\alpha t-p,\qquad \sigma=(b+2)\delta,
 \qquad m=p+(b+2)t=\kappa t-\delta,
 \qquad e=c-m=-\kappa(t-t_0)+\delta.
\]
Call the pair admissible if
\begin{equation}
 p,t\ge1,\qquad p+t\le n,\qquad -(b+2)\le\sigma\le b.
 \label{eq:admissibility}
\end{equation}
Define
\[
 E(p,t)=p(2n-1-p)-(b+2)pt-(-\sigma)_+(n-p-t),
 \qquad Q(p,t)=bc^2-DE(p,t),
\]
and let $Q_n$ be the minimum of $bc^2$ and the costs $Q(p,t)$ of
all admissible pairs. The candidate $bc^2$ represents never betting.

\begin{lemma}[Finite-game cost and localization]
\label{lem:finite}
Put
\[
 \Delta_b=\frac{bD}{4(b+2)^2}+\frac14,
 \qquad \varpi_b=(b+2)\min\{b,1/2\}.
\]
Then $0\le W(n)\le Q_n/D$ for every $n\ge2$, and
\begin{equation}
 \frac{Q_n}{D}-\Delta_b\le W(n)\le\frac{Q_n}{D}
 \qquad(n>2+b/2).
 \label{eq:bounded_correction}
\end{equation}
For every admissible pair,
\begin{align}
 Q(p,t)&=be^2+(b+2)\sigma(c+e) &&(\sigma\ge0),\label{eq:positive_cost}\\
 Q(p,t)&=be^2+bse+b(b+2)sc+\frac D2s-(b+1)s^2
 &&(\sigma=-s\le0).\label{eq:negative_cost}
\end{align}
Moreover,
\begin{align}
 Q(p,t)&\ge\min\{bc^2/4,\,\varpi_b|\sigma|(c-1)\},\label{eq:cost_lower_sigma}\\
 Q(p,t)&\ge\min\{bc^2/4,\,b((|e|-(b+2)/2)_+)^2\},\label{eq:cost_lower_e}\\
 Q(p,t)&\le b\bigl(|e|+(b+2)/2\bigr)^2
 +(b+1)(b+2)|\sigma|(c+|e|+1).\label{eq:cost_upper}
\end{align}
In particular, if $Q_n<bc^2/4$, every minimizing pair is admissible
and satisfies
\begin{equation}
 |\delta|\le C_b\frac{Q_n}{n},\qquad
 |e|\le C_b(1+\sqrt{Q_n}),\qquad
 |t-t_0|\le C_b(1+\sqrt{Q_n}),
 \label{eq:localization}
\end{equation}
where the constant depends only on $b$.
\end{lemma}

\begin{proof}
The scalar minimization and the bounds through
\eqref{eq:cost_upper} are Theorem~15 and Lemma~27 of \cite{KK};
\eqref{eq:negative_cost} is the expanded form of its negative-$\sigma$
identity. To obtain \eqref{eq:localization}, note that a cost below
$bc^2/4$ excludes the no-bet candidate. The two lower bounds then
imply
\[
 \varpi_b|\sigma|(c-1)\le Q_n,
 \qquad
 |e|\le\frac{b+2}{2}+\sqrt{Q_n/b}.
\]
Since $c-1=n-3/2\ge n/4$ for $n\ge2$, the first two localization
estimates follow. Finally, $|\delta|\le1$ on the admissible strip and
$t-t_0=(\delta-e)/\kappa$, proving the last estimate.
\end{proof}

\section{A uniform upper bound from convergent blocks}
\label{sec:upper}

Assume in this section that $b$, and therefore $\alpha$, is irrational.
Let $p_k/q_k$ denote the continued-fraction convergents of $\alpha$.
We use the standard estimates
\begin{equation}
 \frac1{q_k+q_{k+1}}
 <|q_k\alpha-p_k|<\frac1{q_{k+1}},
 \label{eq:cf_errors}
\end{equation}
as well as their best-approximation property; see \cite[Chapters~10--11]{HW}.
Initial convergents with repeated denominator $1$ are immaterial to
every asymptotic statement below.

\begin{lemma}[Convergent-block bound]
\label{lem:upper}
There are constants $q_0(b)$ and $C_b>0$ such that, for every
convergent denominator $q=q_k\ge q_0(b)$ and every $n\ge C_bq$,
\begin{equation}
 W(n)\le C_b\left(q^2+\frac nq\right).
 \label{eq:convergent_upper}
\end{equation}
The constants are independent of $k$ and $n$. Consequently,
$W(n)=o(n)$ for every irrational bet.
\end{lemma}

\begin{proof}
In any block $t=a,a+1,\ldots,a+q-1$, the points $\alpha t$ modulo
one lie within $1/q_{k+1}$ of the translated grid
$a\alpha+jp_k/q$, $0\le j<q$. Indeed, the error at index $j$ is
$j|\alpha-p_k/q|<1/q_{k+1}$. Since $p_k$ is coprime to $q$, this
grid consists of $q$ equally spaced points. Some $t$ in the block
therefore satisfies
\begin{equation}
 \|\alpha t\|\le\frac1{2q}+\frac1{q_{k+1}}
 \le\frac3{2q}.
 \label{eq:block_grid}
\end{equation}
Use the block ending at $\lfloor t_0\rfloor$, and let $p$ be the
nearest integer to $\alpha t$. Then
\[
 t_0-q<t\le t_0,\qquad
 |\delta|\le\frac3{2q},\qquad
 |e|\le\kappa q+\frac12.
\]
We check all feasibility conditions explicitly. It suffices to take
$q\ge\lceil2/\alpha\rceil$ and $n\ge4\kappa q$. Since
$c\ge n/2$, we then have $t_0\ge2q$, hence $t\ge q\ge1$ and
$p\ge1$. Also $|\delta|\le3\alpha/4$ ensures the strip in
\eqref{eq:admissibility}. Finally,
\[
 p+t\le(1+\alpha)t_0+\frac12
 =\frac{2c}{b+4}+\frac12<n.
\]
Substitution into \eqref{eq:cost_upper} gives
$Q(p,t)\ll_b q^2+n/q+1$. The constant term is absorbed by $q^2$,
and $W(n)\le Q_n/D\le Q(p,t)/D$ proves
\eqref{eq:convergent_upper}, after enlarging one common constant.

Fix an arbitrarily large convergent denominator $q$ and let
$n\to\infty$ in \eqref{eq:convergent_upper}. It follows that
\[
 \limsup_{n\to\infty}\frac{W(n)}n\le\frac{C_b}{q}.
\]
Letting $q\to\infty$ through the convergent denominators proves
sublinearity.
\end{proof}

\section{A determinant obstruction and large excursions}
\label{sec:excursions}

\begin{lemma}[Determinant bound]
\label{lem:determinant}
Fix consecutive convergent denominators $q=q_k$, $q'=q_{k+1}$, and
put $\delta_k=q\alpha-p_k$. For every $n$ with $Q_n<bc^2/4$,
\begin{equation}
 d_{k,n}:=\left\|\frac{\delta_kc}{\kappa}\right\|
 \le C_b\left(\frac{qQ_n}{n}
       +\frac{1+\sqrt{Q_n}}{q'}\right).
 \label{eq:determinant_bound}
\end{equation}
The constant is independent of $k$ and $n$.
\end{lemma}

\begin{proof}
For every integer pair $(p,t)$,
\[
 q(\alpha t-p)-\delta_k(t-t_0)
 =p_kt-qp+\delta_kt_0.
\]
The first two terms on the right are integers, so
\[
 \|\delta_kt_0\|
 \le q|\alpha t-p|+|\delta_k|\,|t-t_0|.
\]
Choose a minimizing pair and apply \eqref{eq:localization} and
$|\delta_k|<1/q'$. This proves \eqref{eq:determinant_bound}.
\end{proof}

\begin{lemma}[Uniform counting of a slowly advancing phase]
\label{lem:phase}
Let $0<|s|<1/2$, let $I$ be an interval of $L\ge1$ consecutive
integers, and let $J$ be an interval on $\mathbb R/\mathbb Z$.
Uniformly in the initial phase $\theta$, the starting integer of
$I$, and the endpoints of $J$,
\begin{equation}
 \#\{n\in I:sn+\theta\pmod1\in J\}
 =|J|L+O\bigl(L|s|+|s|^{-1}+1\bigr),
 \label{eq:phase_count}
\end{equation}
with an absolute implied constant. The same assertion holds for a
union of a fixed bounded number of intervals, with a constant
depending only on that number.
\end{lemma}

\begin{proof}
Reflection reduces the assertion to $s>0$. Compare the sum with
the integral of the periodic function
$\mathbf1_J(st+\theta\pmod1)$ over the corresponding real interval
of length $L$. A unit interval contributes to the sum--integral
discrepancy only if the phase crosses an endpoint of $J$, including
a crossing at an integer time. There are $O(Ls+1)$ such crossings.
The integral over each complete rotation is $|J|/s$; the at most
two incomplete end rotations have total error $O(s^{-1})$.
This proves \eqref{eq:phase_count}. Adding estimates proves the
finite-union version. In particular, the estimate remains uniform
when the endpoints of $J$ vary or its length tends to zero.
\end{proof}

\begin{lemma}[Uniform excursion scale]
\label{lem:excursions}
Let
\[
 N_k=q_kq_{k+1}^{2}.
\]
There are constants $c_b,C_b>0$ such that, for all sufficiently
large $k$,
\begin{equation}
 W(n)\le C_bq_{k+1}^{2}
 \qquad(N_k\le n\le2N_k).
 \label{eq:excursion_upper}
\end{equation}
There is a subset $G_k$ of the integers in $[N_k,2N_k]$ with
\begin{equation}
 |G_k|=\left(\frac12+o(1)\right)N_k,
 \qquad
 W(n)\ge c_bq_{k+1}^{2}\quad(n\in G_k),
 \label{eq:excursion_lower}
\end{equation}
where $o(1)\to0$ as $k\to\infty$.
\end{lemma}

\begin{proof}
Abbreviate $q=q_k$, $q'=q_{k+1}$ and $N=qq'^2$.
Lemma~\ref{lem:upper}, applied at denominator $q'$, gives
\[
 W(n)\ll_b q'^2+n/q'\le q'^2+2qq'\le3q'^2
 \qquad(N\le n\le2N),
\]
after adjusting the implied constant. Its condition $n\ge C_bq'$
holds for all sufficiently large $k$, since $N/q'=qq'\to\infty$.

Define
\[
 G_k=\{n\in\mathbb Z:N\le n\le2N,\ d_{k,n}\ge1/4\}.
\]
If $Q_n<bc^2/4$ and $Q_n<\varepsilon q'^2$, then
\eqref{eq:determinant_bound} gives
\[
 d_{k,n}\le C_b\bigl(\varepsilon+\sqrt\varepsilon+1/q'\bigr).
\]
Choose a fixed $\varepsilon>0$ so small that the first two terms
on the right sum to less than $1/8$, and then take $k$ large enough
that the last term is less than $1/8$. This contradicts
$d_{k,n}\ge1/4$. The alternative $Q_n\ge bc^2/4$ also implies
$Q_n\ge\varepsilon q'^2$ for all sufficiently large $k$, because
$c\ge n/2$ and $N^2/q'^2=q^2q'^2\to\infty$.
Thus $Q_n\ge\varepsilon q'^2$ on $G_k$. The fixed correction in
\eqref{eq:bounded_correction} is absorbed by $q'^2$, proving the
lower bound in \eqref{eq:excursion_lower}.

It remains to count $G_k$. Its phase is
\[
 \frac{\delta_k}{\kappa}\left(n-\frac12\right),
 \qquad \frac1{2\kappa q'}<\frac{|\delta_k|}{\kappa}
                         <\frac1{\kappa q'},
\]
where we used $q\le q'$ and \eqref{eq:cf_errors}. The condition
of distance at least $1/4$ is membership in a circle interval of
length $1/2$. Lemma~\ref{lem:phase}, with $L=N+1$, gives relative
error
\[
 O_b\left(\frac1{q'}+\frac{q'}N+\frac1N\right)=o(1).
\]
This proves the cardinality assertion.
\end{proof}

\begin{lemma}[An infinite bounded-loss subsequence]
\label{lem:bounded_subsequence}
For every irrational $b>0$, there are infinitely many $n$ such that
$W(n)<b+3$.
\end{lemma}

\begin{proof}
This is Theorem~16(d) of \cite{KK}; the short argument is included
to make the later logarithmic liminf explicit. Take the infinitely
many convergents with $\delta_k=q_k\alpha-p_k>0$, and use
$(p,t)=(p_k,q_k)$. Put $m=p+(b+2)t=\kappa t-\delta_k$ and
$n=\lceil m\rceil$. Then $|e|\le1/2$ and $c+e\le m+1$.
For all sufficiently large such indices, the pair is admissible:
the strip follows from $\delta_k\to0$, positivity is immediate,
and $p+t=(2m-\sigma)/(b+4)<m\le n$.
Also $q_{k+1}\ge q_k+1$, so
\eqref{eq:positive_cost} gives
\[
 Q(p,t)
 <\frac b4+\frac{(b+2)^2}{t+1}(\kappa t+1)
 \le\frac b4+(b+2)D.
\]
Here $\kappa>1$ was used in the last step. Hence
\[
 W(n)\le\frac{Q(p,t)}D<b+2+\frac b{4D}<b+3.
\]
The constructed deck sizes tend to infinity.
\end{proof}

\section{The sharp Diophantine growth theorem}
\label{sec:growth}

\begin{proof}[Proof of Theorem~\ref{thm:growth}]
Sublinearity was proved in Lemma~\ref{lem:upper}. First establish
\eqref{eq:main_power}. Suppose $W(n)\le K n^\gamma$ for all
large $n$. With $q=q_k$ and $q'=q_{k+1}$, choose any
$n\in G_k$ from Lemma~\ref{lem:excursions}. Then
\[
 q'^2\ll_{b,K,\gamma}(qq'^2)^\gamma,
 \qquad\text{hence}\qquad
 q'\ll_{b,K,\gamma}q^{\gamma/[2(1-\gamma)]}=q^a.
\]
Conversely, assume $q_{k+1}\le Kq_k^a$ for all sufficiently large
$k$. Given large $n$, choose the first convergent denominator $q'$
above $n^{1-\gamma}$, and let $q$ be its predecessor. Then
\[
 n^{1-\gamma}<q'\le Kq^a\le K n^{a(1-\gamma)}
 =K n^{\gamma/2}.
\]
Since $\gamma/2<1$, the hypothesis of Lemma~\ref{lem:upper}
holds at denominator $q'$ for all large $n$. That lemma gives
\[
 W(n)\ll_b q'^2+n/q'\ll_{b,K,\gamma} n^\gamma.
\]

To prove the second equivalence in \eqref{eq:main_power}, a
uniform lower bound $q^a\|q\alpha\|\ge c>0$, applied at $q=q_k$,
and \eqref{eq:cf_errors} give $q_{k+1}<c^{-1}q_k^a$.
Conversely, if $q_k\le q<q_{k+1}$, the best-approximation property
of convergents gives
\[
 \|q\alpha\|\ge\|q_k\alpha\|
 >\frac1{q_k+q_{k+1}}
 \ge\frac1{(1+K)q_k^a},
\]
where $a\ge1$ is used in the last inequality. Multiplication by
$q^a\ge q_k^a$ gives a uniform positive lower bound. The finitely
many earlier denominators can be included because $\alpha$ is
irrational. This completes \eqref{eq:main_power} and its
endpoint \eqref{eq:badly_approximable_criterion}.

For $\gamma<2/3$, Lemma~\ref{lem:excursions} gives infinitely
many $n\in[N_k,2N_k]$ with
\[
 W(n)\gg_b q_{k+1}^2
 \ge (q_kq_{k+1}^2)^{2/3}
 \ge 2^{-2/3}n^{2/3},
\]
since $q_{k+1}\ge q_k$. This excludes $O(n^\gamma)$.

It remains to identify the logarithmic upper exponent. Set
\[
 \omega=\limsup_{k\to\infty}
          \frac{\log q_{k+1}}{\log q_k}\in[1,\infty].
\]
If $\omega<\infty$, choose any $\tau>\omega$. Eventually
$q_{k+1}\le q_k^\tau$. For a large $n$, take the first
convergent denominator $q'$ above $n^{1/(2\tau+1)}$.
Its predecessor is at most this threshold, so
\[
 n^{1/(2\tau+1)}<q'\le n^{\tau/(2\tau+1)}.
\]
Lemma~\ref{lem:upper} yields
\[
 W(n)\ll_{b,\tau}n^{2\tau/(2\tau+1)}.
\]
Letting $\tau\downarrow\omega$ gives an upper logarithmic
exponent at most $2\omega/(1+2\omega)$. If $\omega=\infty$,
sublinearity gives the upper exponent $1$.

For the reverse inequality, choose $n_k\in G_k$ along convergents
approaching the defining limsup for $\omega$. Then
\[
 \frac{\log(1+W(n_k))}{\log n_k}
 \ge
 \frac{2\log q_{k+1}+O_b(1)}
      {\log q_k+2\log q_{k+1}+O(1)}.
\]
This proves that the upper logarithmic exponent is exactly
$2\omega/(1+2\omega)$, with value $1$ at $\omega=\infty$.

The classical identity $\mu(\alpha)=1+\omega$ follows from
\eqref{eq:cf_errors} after division by $q_k$ and Legendre's
criterion: every reduced rational with error less than
$1/(2q^2)$ is a convergent \cite[Chapter~10]{HW}. Thus
convergents determine every approximation exponent above two,
and already give exponent at least two.

Finally $\mu(\alpha)=\mu(b)$. To check this directly, a reduced
approximation $p/q\to b$ transforms to $p/(p+2q)\to\alpha$.
Its reduction factor divides $2$, its denominator is comparable
to $q$, and
\[
 \left|\frac b{b+2}-\frac p{p+2q}\right|
 =\frac{2q}{(b+2)|p+2q|}\left|b-\frac pq\right|.
\]
The multiplicative factor is bounded above and below by positive
constants for approximations sufficiently close to $b$.
The inverse transformation $p/q\mapsto2p/(q-p)$ has the same
properties near $\alpha\in(0,1)$. Denominator and error
comparability preserve the supremal approximation exponent,
proving equality. They also preserve the uniform lower bound
\(\inf_{q\ge1}q\|qb\|>0\), since this is a lower bound on
\(q^2|b-p/q|\) over rational approximants. Thus bounded type
for the bet \(b\) is equivalent to bounded type for \(\alpha\).
This establishes the limsup in
\eqref{eq:main_exponent} in the stated form. The liminf is zero
by Lemma~\ref{lem:bounded_subsequence} and $W(n)\ge0$.
\end{proof}

\begin{remark}
The critical exponent and attainment of a uniform bound at that
exponent are different assertions. For example, if $\mu(b)=2$
but $\alpha$ has unbounded partial quotients, the logarithmic
limsup is $2/3$ while $W(n)/n^{2/3}$ is unbounded.
The upper bound \eqref{eq:convergent_upper} is not a pointwise
two-sided estimate: the bounded subsequence in
Lemma~\ref{lem:bounded_subsequence} persists for every irrational
bet.
\end{remark}

\section{Quantitative escape for unbounded partial quotients}

\begin{proposition}\label{prop:escape}
For each fixed \(M\ge0\), inequality \eqref{eq:main_escape} holds for
all sufficiently large convergent indices.
\end{proposition}

\begin{proof}
Write \(q=q_k\), \(q'=q_{k+1}\), and
\[
 N=qq'^2,\qquad n_0=q^2q',\qquad r=q'/q.
\]
For large \(k\), one has \(q'\ge q\) and \(2\le n_0\le N\).
If \(n_0\le n\le N\) and \(Y_n\le M\), Lemma~\ref{lem:finite} gives
\[
 Q_n\le D(Mn^{2/3}+\Delta_b).
\]
This is less than \(bc^2/4\), uniformly on the indicated interval for
all sufficiently large \(k\), since \(n_0\to\infty\).
The determinant estimate \eqref{eq:determinant_bound} therefore yields
\begin{align*}
 d_n
 :=\left\|\frac{q\alpha-p_k}{\kappa}
           \left(n-\tfrac12\right)\right\|
 &\le C_{b,M}\left(
       qn^{-1/3}+\frac qn+\frac{n^{1/3}}{q'}+\frac1{q'}
     \right)\\
 &\le C_{b,M}\left(r^{-1/3}+\frac1{q'}\right)
 =:\varepsilon_k.
\end{align*}
The second inequality follows from
\[
 qn^{-1/3}\le r^{-1/3},\qquad
 \frac{n^{1/3}}{q'}\le r^{-1/3},\qquad
 \frac qn\le\frac1{qq'}.
\]

The phase slope has magnitude
\[
 s_k=\frac{|q\alpha-p_k|}{\kappa}\asymp_b\frac1{q'}.
\]
Lemma~\ref{lem:phase} applies uniformly to the circle interval
\(\{x:\|x\|\le\varepsilon_k\}\), allowing a union of two intervals
when written in \([0,1)\). Its circle length is at most
\(\min(1,2\varepsilon_k)\). If \(\varepsilon_k\ge1/2\), the desired
bound is already trivial after increasing the constant; otherwise
the number of eligible \(n\) in \([n_0,N]\) is at most
\[
 2\varepsilon_k N
   +C_b\left(\frac N{q'}+q'+1\right).
\]
The earlier prefix has at most \(n_0\) integers. Dividing by \(N-1\),
and using
\[
 \frac{n_0}{N}=r^{-1},\qquad
 \frac{q'}N=\frac1{qq'},\qquad r^{-1}\le r^{-1/3},
\]
proves \eqref{eq:main_escape}.
\end{proof}

If the partial quotients are unbounded, the recurrence for the
convergent denominators gives a subsequence with \(q'/q\to\infty\).
Proposition~\ref{prop:escape} shows that every fixed bounded interval
has mass tending to zero along the corresponding prefixes. Such a
subsequence cannot converge to a probability measure on
\([0,\infty)\). This proves the unbounded-type part of
Theorem~\ref{thm:distribution}.

\section{Lattice limits for badly approximable bets}
\label{sec:lattice}

Throughout this section, $\alpha$ is badly approximable. Thus there is a
constant $c_\alpha>0$ such that
\begin{equation}
 |q(p-q\alpha)|\ge c_\alpha
 \qquad(p,q\in\mathbb Z,\ q\ne0).
 \label{eq:badly-approximable}
\end{equation}
Define the covolume-one lattice and the diagonal maps
\[
 L_\alpha=\{(t,\alpha t-p):p,t\in\mathbb Z\},\qquad
 g_r=\operatorname{diag}(r^{-1},r),\qquad
 \Lambda_R=g_RL_\alpha.
\]
The limiting cost function is
\begin{equation}
 F(x,y)=Ax^2+B y_++C y_-,\qquad
 A=\frac{bD}{(b+2)^2},\quad B=\frac{(b+2)^2}{D},\quad C=bB,
 \label{eq:lattice-cost}
\end{equation}
where $y_+=\max(y,0)$ and $y_-=\max(-y,0)$. All three coefficients
are positive. A related planar lattice representation of a rotation
sequence appears in Marklof and Str\"ombergsson's proof of the three
gap theorem \cite{MS}. Here the deck size determines both the diagonal
scale and a horizontal translation; the observable is the minimum of
$F$ on the translated lattice. We use the usual topology of lattices: convergence means that
basis matrices can be chosen to converge to a basis matrix of the limiting
lattice.

\subsection{Compact bases and the affine reduction}

\begin{lemma}\label{lem:compact-bases}
The lattices $\Lambda_R$, $R\ge1$, have basis matrices of determinant one
whose entries and inverses are uniformly bounded. In particular, they belong
to a compact family of lattices and have uniformly bounded covering radii.
\end{lemma}

\begin{proof}
For sufficiently large $R$, choose consecutive convergent denominators with
$q_k\le R<q_{k+1}$. The vectors
\[
 \left(\frac{q_k}{R},R(q_k\alpha-p_k)\right),\qquad
 \left(\frac{q_{k+1}}{R},R(q_{k+1}\alpha-p_{k+1})\right)
\]
form a lattice basis, with determinant $\pm1$. Bounded partial quotients give
a uniform bound on $q_{k+1}/q_k$, which bounds their first coordinates.
The convergent-error estimates bound their second coordinates in absolute
value by one. Reverse one column if necessary to obtain determinant one.
The inverses are then bounded as well. The remaining bounded interval of
$R$ is handled by applying $g_R$ to a fixed basis of $L_\alpha$.
These basis matrices lie in a compact subset of
$\operatorname{SL}_2(\mathbb R)$. A fundamental parallelogram from any of
them has uniformly bounded diameter, giving the covering-radius assertion.
\end{proof}

\begin{lemma}\label{lem:affine-reduction}
Put $c=n-1/2$ and $R=c^{1/3}$. Uniformly as $n\to\infty$,
\begin{equation}
 Y_n=\min_{v\in\Lambda_R-(c/(\kappa R),0)}F(v)
       +O_b(n^{-2/3}).
 \label{eq:affine-reduction}
\end{equation}
In particular, the numbers $Y_n$, $n\ge2$, are bounded.
\end{lemma}

\begin{proof}
Write $t_0=c/\kappa$ and introduce the scaled coordinates
\[
 X=\frac{t-t_0}{R},\qquad Y=R(\alpha t-p).
\]
As $(p,t)$ ranges over $\mathbb Z^2$, these coordinates range over the
affine lattice in \eqref{eq:affine-reduction}. The variables in
Lemma~\ref{lem:finite} satisfy
\[
 e=-\kappa RX+Y/R,\qquad \sigma=(b+2)Y/R.
\]
Substitution in the two exact polynomial branches of that lemma gives
\begin{equation}
 \frac{Q(p,t)}{DR^2}=F(X,Y)+O_b(R^{-2})
 \label{eq:scaled-polynomial}
\end{equation}
uniformly on each fixed bounded set of $(X,Y)$. For example, the leading
terms for $\sigma\ge0$ are $b\kappa^2X^2/D$ and
$(b+2)^2Y/D$. For $\sigma\le0$ the leading linear term is
$b(b+2)^2(-Y)/D$. The remaining terms are of orders $R^{-2}$,
$R^{-3}$ and $R^{-4}$ on bounded sets.

By Lemma~\ref{lem:compact-bases}, every translate has a point with bounded
$(X,Y)$. For that point,
\[
 t=\frac c\kappa+O_b(R),\qquad
 p=\frac{\alpha c}\kappa+O_b(R),\qquad
 p+t=\frac{2c}{b+4}+O_b(R),\qquad \sigma=O_b(R^{-1}).
\]
Consequently $p,t\ge1$, $p+t\le n$, and
$-(b+2)\le\sigma\le b$ for all sufficiently large $n$. This is an
admissible finite-game candidate of cost $Q=O_b(R^2)$. Hence
$Q_n=O_b(R^2)<bc^2/4$ eventually, and the no-bet candidate does not minimize.
The localization estimates \eqref{eq:localization} now give
$\sigma=O_b(R^{-1})$ and $e=O_b(R)$ for every finite-game minimizer.
Thus all such minimizers have bounded $(X,Y)$.

Conversely, $F$ is coercive, and the uniform covering bound gives a uniform
upper bound on its affine-lattice minimum. Every minimizer of $F$ therefore
has bounded $(X,Y)$ and is an admissible finite-game candidate for large
$n$. Comparing the two minima by \eqref{eq:scaled-polynomial}, and then
using $W(n)=Q_n/D+O_b(1)$ from Lemma~\ref{lem:finite}, proves the assertion
with denominator $c^{2/3}$. Replacing it by $n^{2/3}$ changes the normalized
quantity by $O_b(n^{-1})$, since the lattice minimum is bounded. This is
absorbed in the stated error. Enlarging the bound to include the finitely
many remaining $n$ proves the final assertion.
\end{proof}

\subsection{The full family of prefix limits}

For any full-rank lattice $\Lambda$, let $\mu_\Lambda$ denote the law of
\[
 \min_{v\in\Lambda+U}F(v),
\]
where $U$ is Haar-uniform modulo $\Lambda$. For a covolume-one lattice define
\begin{equation}
 \nu_\Lambda=\int_0^1\mu_{g_{s^{1/3}}\Lambda}\,ds,
 \label{eq:prefix-mixture}
\end{equation}
where the integral denotes the mixture of probability measures. Let
$\Omega_\alpha$ be the set of limits of $\Lambda_R$ as $R\to\infty$.
Lemma~\ref{lem:compact-bases} shows that this set is nonempty and compact.
It is invariant under every $g_r$, $r>0$: if $\Lambda_{R_j}\to\Lambda$,
then $\Lambda_{rR_j}\to g_r\Lambda$, and the reverse inclusion follows by
using $r^{-1}$. The same limit set is obtained from $R=N^{1/3}$ with
integer $N$, since $N_j=\lfloor R_j^3+1/2\rfloor$ satisfies
$N_j^{1/3}/R_j\to1$.

We first record the continuity needed below. If $h$ is bounded and continuous,
put
\[
 \Phi_h(r,S,z)=h\left(\min_{k\in\mathbb Z^2}
                   F\bigl(g_rS(k+z)\bigr)\right),
 \qquad z\in\mathbb R^2/\mathbb Z^2.
\]
This function is continuous for $r>0$ and invertible $S$, and uniformly
continuous on compact parameter sets. Indeed, with $z$ represented in
$[0,1]^2$, the choice $k=0$ bounds the minimum uniformly on such a set.
Coercivity of $F$ and boundedness of $(g_rS)^{-1}$ then restrict all minimizing
$k$ to one finite set. The minimum of those finitely many continuous
functions is continuous; periodicity in $z$ gives the assertion on the
torus. In particular, $\Lambda\mapsto\mu_\Lambda$ is weakly continuous
in local convergent basis coordinates.

\begin{theorem}\label{thm:cluster}
If $N_j\to\infty$ and $\Lambda_{N_j^{1/3}}\to\Lambda$, then
\begin{equation}
 P_{N_j}\Longrightarrow\nu_\Lambda.
 \label{eq:cluster-law}
\end{equation}
Consequently, the complete set of subsequential weak limits of $P_N$ is
\begin{equation}
 \{\nu_\Lambda:\Lambda\in\Omega_\alpha\}.
 \label{eq:cluster-set}
\end{equation}
\end{theorem}

\begin{proof}
Let $R_j=N_j^{1/3}$. Choose basis matrices $S_j\to S$ for
$\Lambda_{R_j}\to\Lambda$. Equivalently, one may first extract convergent
subsequences of the bounded bases from Lemma~\ref{lem:compact-bases}; the
limit obtained below is basis invariant, which then gives convergence along
the original lattice-convergent subsequence.

For $c_n=n-1/2$, define
\[
 z_{n,j}=-\frac{c_n}{\kappa R_j}S_j^{-1}e_1
          \pmod{\mathbb Z^2}.
\]
Fix a nonzero Fourier mode $\ell\in\mathbb Z^2$. The dual vector
$w_j=S_j^{-T}\ell$ is bounded and belongs to $\Lambda_{R_j}^*$, so it has
the form
\begin{equation}
 w_j=\bigl(R_j(p_j-q_j\alpha),q_j/R_j\bigr),
 \qquad p_j,q_j\in\mathbb Z.
 \label{eq:dual-vector}
\end{equation}
For large $j$ we have $q_j\ne0$, since otherwise a nonzero such vector has
first coordinate of magnitude at least $R_j$. By
\eqref{eq:badly-approximable},
\[
 |(w_j)_1(w_j)_2|\ge c_\alpha.
\]
Boundedness of $w_j$ therefore gives constants $a_\ell,A_\ell>0$ with
$a_\ell\le |(w_j)_1|\le A_\ell$. Geometric summation yields, for every
interval $I$ of consecutive integers,
\begin{equation}
 \left|\sum_{n\in I}e^{2\pi i\langle\ell,z_{n,j}\rangle}\right|
 \le\frac{2}{|1-e^{-2\pi i(w_j)_1/(\kappa R_j)}|}
 =O_{b,\ell}(R_j).
 \label{eq:fourier-sum}
\end{equation}
The bound is uniform in the starting point and length of $I$. The denominator
estimate follows because its frequency has magnitude between positive
constant multiples of $R_j^{-1}$ and is less than $1/2$ for large $j$.

Fix $0<\eta<1$ and a bounded continuous $h$. For
$\eta N_j\le n\le N_j$, the affine lattice in
\eqref{eq:affine-reduction} is exactly
\[
 g_{(c_n/N_j)^{1/3}}S_j(\mathbb Z^2+z_{n,j}).
\]
The approximation lemma, boundedness of its costs, and uniform continuity
on compact parameter sets therefore give
\[
 \frac1{N_j}\sum_{\eta N_j\le n\le N_j}h(Y_n)
 =\frac1{N_j}\sum_{\eta N_j\le n\le N_j}
   \Phi_h\bigl((c_n/N_j)^{1/3},S,z_{n,j}\bigr)+o(1).
\]
Partition $n/N_j\in[\eta,1]$ into finitely many short intervals and freeze
the first argument of $\Phi_h$ in each interval. Approximate each resulting
continuous torus function uniformly by a finite trigonometric polynomial.
Every nonzero Fourier mode contributes $O(R_j)$ by
\eqref{eq:fourier-sum}, which vanishes after division by $N_j=R_j^3$.
The constant modes give the Haar integrals. First taking $j\to\infty$,
then refining the partition and the Fourier approximations, gives
\[
 \lim_{j\to\infty}\frac1{N_j}
       \sum_{\eta N_j\le n\le N_j}h(Y_n)
 =\int_\eta^1\int h\,d\mu_{g_{s^{1/3}}\Lambda}\,ds.
\]
The omitted prefix has mass at most $\eta+o(1)$, and $h$ is bounded.
Letting $\eta\downarrow0$, and replacing $N_j$ by $N_j-1$ in the
normalization, proves \eqref{eq:cluster-law}.

Every subsequence of indices has a further lattice-convergent subsequence
by Lemma~\ref{lem:compact-bases}. Conversely every $\Lambda\in\Omega_\alpha$
is obtained along integer prefixes, as noted above. These two observations
prove \eqref{eq:cluster-set}.
\end{proof}

\subsection{The geometric obstruction to a constant law}

\begin{lemma}\label{lem:geometry}
For any full-rank lattice $\Lambda$ and any $A,B,C>0$, the law
$\mu_{g_r\Lambda}$ associated with $F(x,y)=Ax^2+B y_++C y_-$ is not
constant on any nonempty open interval of $r>0$.
\end{lemma}

\begin{proof}
Put $K_z=\{F\le z\}$, $M=\max(B,C)$ and $m=\min(B,C)$.
The difference body $K_z-K_z$ is symmetric in both coordinates:
$K_z$ is horizontally symmetric, and every difference body is centrally
symmetric. For $X,Y\ge0$, let $\tau(X,Y)$ be the least $z$ such that
$(X,Y)\in K_z-K_z$.

We calculate this threshold explicitly. Write $a=\sqrt{z/A}$. For a
horizontal displacement $0\le X\le2a$, the maximal vertical displacement is
\[
 H_z(X)=\max_{X-a\le x\le a}
 \left(\frac{z-Ax^2}{B}-\frac{A(x-X)^2-z}{C}\right).
\]
The unconstrained maximum occurs at $x=BX/(B+C)$, which is admissible
exactly when $X\le(B+C)a/M$. If it is inadmissible, the maximum occurs
at the appropriate endpoint. Hence
\[
 H_z(X)=
 \begin{cases}
 \dfrac{B+C}{BC}z-\dfrac{A}{B+C}X^2,
     &X\le\dfrac{B+C}{M}\sqrt{z/A},\\[5pt]
 \dfrac{2X\sqrt{Az}-AX^2}{m},
     &\dfrac{B+C}{M}\sqrt{z/A}\le X\le2\sqrt{z/A}.
 \end{cases}
\]
Solving $Y=H_z(X)$ gives, for $X>0$,
\begin{equation}
 \tau(X,Y)=
 \begin{cases}
 \dfrac{BC}{B+C}Y+\dfrac{ABC}{(B+C)^2}X^2,
     &Y\ge\dfrac{A(M-m)}{m(B+C)}X^2,\\[6pt]
 \dfrac{(AX^2+mY)^2}{4AX^2},
     &0\le Y\le\dfrac{A(M-m)}{m(B+C)}X^2.
 \end{cases}
 \label{eq:contact-threshold}
\end{equation}
The two expressions agree at the branch boundary. Also
$\tau(0,Y)=BCY/(B+C)$ and $\tau(X,0)=AX^2/4$, including the case $B=C$.

Define the first-overlap threshold
\begin{equation}
 \delta_\Lambda(r)=
 \min_{v\in\Lambda\setminus\{0\}}
          \tau(|v_x|/r,r|v_y|).
 \label{eq:first-overlap}
\end{equation}
It is positive and the minimum is attained: each bounded sublevel set of
$\tau$ is a compact difference body, and $\Lambda$ is discrete.
On any compact $r$-interval only finitely many lattice vectors can minimize.
Indeed one fixed nonzero vector bounds the minimum above by some number
$T$, and all minimizing vectors then belong to
$\bigcup_r g_r^{-1}(K_T-K_T)$, a compact set.

Set $r=e^u$. For a fixed vector with both coordinates nonzero, the branch
condition in \eqref{eq:contact-threshold} changes at most once, since
$Y/X^2$ is a positive constant times $e^{3u}$. The two possible branch
expressions have the forms
\[
 a_1e^{-2u}+a_2e^u,
 \qquad
 a_3e^{-2u}+a_4e^u+a_5e^{4u},
\]
with positive coefficients. Each is strictly convex and hence meets a fixed
level in at most two points. Axis vectors give a positive multiple of
$e^u$ or $e^{-2u}$ and have the same finite-level-set property.
If $\delta_\Lambda$ were constant on an open interval, a compact subinterval
would therefore be covered by finitely many finite level sets, which is
impossible. Thus $\delta_\Lambda$ is not constant on any open interval.

Let $d$ be the covolume of $\Lambda$, and let $\pi_r$ denote projection onto
$\mathbb R^2/g_r\Lambda$. Haar measure gives
\[
 \mu_{g_r\Lambda}([0,z])=\frac{\operatorname{area}(\pi_r(K_z))}{d}.
\]
For $z<\delta_\Lambda(r)$ the lattice translates have disjoint interiors,
and this equals $\operatorname{area}(K_z)/d$. For
$z>\delta_\Lambda(r)$, some two translates overlap in positive area, so
the equality becomes a strict inequality in the direction $<$.
To justify positivity of the overlap, use strict nesting
$K_{z'}\subset\operatorname{int}K_z$ for $z'<z$ and
$\operatorname{int}(K_z-K_z)=\operatorname{int}K_z-\operatorname{int}K_z$.
Choose $z$ strictly between two different values of $\delta_\Lambda(r)$.
The corresponding distribution functions differ at $z$, proving the lemma.
\end{proof}

\begin{proposition}\label{prop:bounded_nonconvergence}
If $\alpha$ is badly approximable, the empirical probability measures
$P_N$ do not converge weakly.
\end{proposition}

\begin{proof}
Suppose that $P_N\Longrightarrow\nu$, and choose a subsequence
$\Lambda_{N_j^{1/3}}\to\Lambda\in\Omega_\alpha$. For each fixed $r>0$,
the integers $N'_j=\lfloor r^3N_j\rfloor$ satisfy
\[
 \Lambda_{(N'_j)^{1/3}}\longrightarrow g_r\Lambda.
\]
Theorem~\ref{thm:cluster} would therefore imply
$\nu_{g_r\Lambda}=\nu$ for every $r>0$. Changing variables in
\eqref{eq:prefix-mixture} gives
\begin{equation}
 \nu_{g_r\Lambda}=\frac3{r^3}\int_0^r u^2\mu_{g_u\Lambda}\,du.
 \label{eq:prefix-differentiation}
\end{equation}
For bounded continuous $h$, the function
$M_h(u)=\int h\,d\mu_{g_u\Lambda}$ is continuous for $u>0$, by the
finite-minimizer continuity argument above, and is bounded by $\|h\|_\infty$.
Thus the integral at zero is convergent and
\[
 r^3\int h\,d\nu=3\int_0^r u^2M_h(u)\,du
\]
can be differentiated for every $r>0$. It follows that
$M_h(r)=\int h\,d\nu$ for every $r>0$. Since bounded continuous test
functions determine probability measures, $\mu_{g_r\Lambda}$ would be
independent of $r$, contradicting Lemma~\ref{lem:geometry}.
This proves the bounded-type case of Theorem~\ref{thm:distribution}.
\end{proof}

\subsection{A common lower tail despite nonconvergence}

\begin{corollary}\label{cor:smalltail}
For every badly approximable $\alpha=b/(b+2)$, there is a number $z_0>0$
such that, for every $0\le z\le z_0$,
\begin{equation}
 \lim_{N\to\infty}\frac1{N-1}
 \#\left\{2\le n\le N:Y_n\le z\right\}
 =\frac{4(b+1)\sqrt D}{3b^{3/2}(b+2)}z^{3/2}.
 \label{eq:small-tail-density}
\end{equation}
\end{corollary}

\begin{proof}
The map $\Lambda\mapsto\delta_\Lambda(1)$ is continuous on lattices.
Indeed, in local convergent basis coordinates, one fixed nonzero integer
vector gives a uniform upper bound, and coercivity restricts all minimizing
integer vectors to a finite set. It is then the minimum of finitely many
continuous functions. Since $\Omega_\alpha$ is compact, its positive
overlap threshold has a positive minimum. Choose $z_0>0$ strictly below
that minimum.

The invariance of $\Omega_\alpha$ under all $g_r$ implies that, for every
$\Lambda\in\Omega_\alpha$ and $0\le z\le z_0$, all the local laws
appearing in \eqref{eq:prefix-mixture} have distribution function
$\operatorname{area}(K_z)$. Direct integration gives
\[
 \operatorname{area}(K_z)
 =\frac4{3\sqrt A}\left(\frac1B+\frac1C\right)z^{3/2}
 =\frac{4(b+1)\sqrt D}{3b^{3/2}(b+2)}z^{3/2}.
\]
Every $\mu_\Lambda$ is nonatomic: the event that the minimum equals $z$
is contained in a countable union of translates of the zero-area level
set $\{F=z\}$. Every mixture $\nu_\Lambda$ is consequently nonatomic
as well. Theorem~\ref{thm:cluster} therefore gives convergence of the
distribution function to the displayed value along every lattice-convergent
subsequence. Every subsequence has a further such subsequence, so the full
sequence of distribution-function values converges, proving
\eqref{eq:small-tail-density}.
\end{proof}

\begin{remark}
The bounded-type analysis uses the finite-game formulas of \cite{KK},
elementary continued fractions, finite Fourier approximation, and the
geometry of a two-dimensional convex body. Periodic continued fractions
are not required. For quadratic irrationals an additional periodic
description is available, but no assertion about logarithmically weighted
limits for arbitrary irrational bets is needed or made here.
\end{remark}

\section{Completion of the dichotomy and interpretation}

\begin{proof}[Completion of Theorem~\ref{thm:distribution}]
The irrational case is exhausted by bounded and unbounded partial
quotients. The first case is handled by
Proposition~\ref{prop:bounded_nonconvergence}, and the second by
Proposition~\ref{prop:escape}.

For completeness, suppose that \(b\) is rational and write
\(\alpha=p_0/q_0\) in lowest terms, with positive \(p_0,q_0\).
Choose the positive integer \(j\) nearest to
\(c/(\kappa q_0)\), and take \(p=p_0j\), \(t=q_0j\).
For all large \(n\), this pair is admissible:
\(\sigma=0\), \(p,t\ge1\), and
\[
 p+t=\frac{2c}{b+4}+O_b(1)<n.
\]
Also \(|e|\le\kappa q_0/2\), so the exact formula in
Lemma~\ref{lem:finite} gives
\[
 Q(p,t)=be^2\le b\kappa^2q_0^2/4.
\]
Thus \(W(n)\) is bounded, and \(Y_n\to0\). The empirical measures
converge to \(\delta_0\), completing the proof.
\end{proof}

For \(\mu(b)=2,3,4,\infty\), the upper growth exponents are,
respectively, \(2/3,4/5,6/7,1\). At \(\mu(b)=2\), the exponent
alone does not determine whether its critical power bound is
attained: \(W(n)=O(n^{2/3})\) holds exactly for bounded partial
quotients. Unbounded partial quotients of irrationality exponent
two still give the escape in \eqref{eq:main_escape}.

For quadratic irrational bets, bounded type places the game in the
compact, nonconvergent case. The present proof does not require
periodicity of the continued fraction.
No logarithmic-average theorem for arbitrary irrational bets is
used or asserted.

The common lower-tail law in Corollary~\ref{cor:smalltail} explains
why individual counting questions can have stable answers even
when the entire distribution has no limit. Nonconvergence of
\(P_N\) does not mean that every threshold probability oscillates.

\paragraph{Proof status and dependencies.}
The finite-game input is Theorem 15 and Lemma 27 of \cite{KK}.
The asymptotic proofs, including quantitative escape, the moving-basis
Fourier estimate and geometric nonconstancy, are analytic. Three internal
audits examined growth, bounded-type distributions and the finite-game
reduction used for mass escape. The paper awaits formalization.
Priority comparisons refer to the cited version of \cite{KK}.


\begin{thebibliography}{9}
\small
\setlength{\itemsep}{2pt}
\bibitem{vNM}
J. von Neumann and O. Morgenstern,
\emph{Theory of Games and Economic Behavior},
Princeton University Press, Princeton, NJ, 1944, Section~19.

\bibitem{KK}
J. Kulhia and J. Kuikanm\"aki,
\emph{Solutions to Twenty-Eight Problems on von Neumann Poker},
4 December 2026.
Zenodo record 24840890,
\url{https://zenodo.org/records/24840890}.
Theorem 15, Theorem 16, Lemma 27, and Section 23.1.

\bibitem{KTZ}
T. Krityakierne, T. A. Thanatipanonda, and D. Zeilberger,
\emph{Von Neumann and Newman Pokers with Finite Decks},
The Mathematical Intelligencer 47 (2025), 314--322.
\url{https://doi.org/10.1007/s00283-025-10420-2}.

\bibitem{MS}
J. Marklof and A. Str\"ombergsson,
The three gap theorem and the space of lattices,
\emph{American Mathematical Monthly} 124 (2017), 741--745.
\url{https://doi.org/10.4169/amer.math.monthly.124.8.741}.

\bibitem{HW}
G. H. Hardy and E. M. Wright,
\emph{An Introduction to the Theory of Numbers},
6th ed., revised by D. R. Heath-Brown and J. H. Silverman,
Oxford University Press, Oxford, 2008.
Chapters X--XI.
\end{thebibliography}
\end{document}